\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.7cm]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Fbar}{\overline{\mathbb{F}}_p}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\typ}{type}

\title[Recycled roots under reduction and descent]{Recycled roots under reduction and descent\\ in the Casas-Alvero problem}
\author{David Niedbala Giraudin}
\thanks{ORCID 0009-0009-1526-1178. Technical assistance: Claude (Anthropic).}
\date{2 November 2026}

\begin{document}

\begin{abstract}
For a Casas-Alvero polynomial $f$, the type of $f$ is one less than the minimal number of roots of $f$ needed to meet every Hasse derivative $H_1f,\dots,H_{d-1}f$. We show that the type does not increase under reduction modulo a prime and under the descent from degree $np^e$ to degree $n$ in characteristic $p$. Consequently, if no Casas-Alvero polynomial of degree $n$ and type at most $k$ exists over $\overline{\mathbb F}_p$, then none of degree $np^e$ and type at most $k$ exists in characteristic $0$, for every $e\ge 0$. For $k=2$ the hypothesis is equivalent to $p\nmid N_n$ for an explicit integer $N_n$, and we show by a finite computation that $N_n\ne0$ for $3\le n\le 22$ and $n=24$. In particular there is no counterexample of type at most $2$ in degree $24$. This gives infinite families of degrees for which the conjecture is not known and every counterexample has type at least $3$: the degrees $5\cdot 8009^e$, the degrees $6p^e$ for $21$ primes $p$ that are bad for degree $6$, the degrees $7p^e$, $8p^e$, $9p^e$ and $10p^e$ for $13$, $17$, $16$ and $103$ explicit primes $p$ that are bad for these degrees, and the degrees $20p^e$ and $24p^e$ for all primes $p$ outside a finite set (for $20p^e$, including $p=2^{31}-1$). For $k=3$ we obtain the first degrees in which every counterexample has type at least $4$: the degrees $6p^e$ for $p\in\{983,1901,51313000813080529\}$, the degrees $8\cdot397^e$, the degrees $9p^e$ for $p\in\{613,757\}$ and the degrees $10p^e$ for $13$ primes $p$.
\end{abstract}

\maketitle

\section{Introduction}

Let $K$ be a field and $f\in K[x]$ monic of degree $d\ge 2$. Write $H_if$ for the $i$-th Hasse derivative, so that $f(x+t)=\sum_{i\ge0}(H_if)(x)\,t^i$. Following \cite{CLO}, we call $f$ a \emph{CA-polynomial} if $\gcd(f,H_if)\neq 1$ for $1\le i\le d-1$ and $f$ is not of the form $(x-\alpha)^d$ over $\overline K$. The Casas-Alvero conjecture asserts that there are no CA-polynomials in characteristic $0$. It is known in degrees $p^k$ and $2p^k$ \cite{BLSW}, in degrees $3p^k,4p^k$ for most $p$ \cite{DdJ}, in degrees $5p^k,6p^k,7p^k$ for $p$ outside the finite sets of bad primes $B(5),B(6),B(7)$ \cite{CS,CLO}, where $B(n)$ is the set of primes $p$ such that a CA-polynomial of degree $n$ exists over $\overline{\mathbb F}_p$, and in degree $12$ \cite{CLO}. The smallest open degree is $20$. A proof of the conjecture in all degrees has been announced in \cite{Gh}; in this note a degree is called open when it is not covered by the results listed above, and nothing below depends on \cite{Gh}.

\begin{definition}
A \emph{recycling set} of a CA-polynomial $f$ is a set $R$ of roots of $f$ in $\overline K$ such that for every $1\le i\le d-1$ some $\theta\in R$ satisfies $H_if(\theta)=0$. The \emph{type} of $f$ is $\typ(f)=\min|R|-1$ \cite[\S1.2]{CLO}.
\end{definition}

If $R=\{\theta\}$ then $H_if(\theta)=0$ for $0\le i\le d-1$ and $f=(x-\theta)^d$; hence $\typ(f)\ge 1$ always. In characteristic $0$ one has $\typ(f)\ge2$ \cite[\S2.2]{CLO}; the type-one values are identified with MacMahon's descent numbers in \cite{Mar}. Counterexamples of type $2$ were excluded in degree $12$ \cite{CLO} and in degree $20$ \cite[Thm.~7.10]{Mas} (see Remark~\ref{rem:mas}).

Our main tool is the following transfer statement.

\begin{theorem}\label{thm:transfer}
Let $p$ be a prime, $e\ge0$, $n\ge2$, $d=np^e$ and $k\ge1$. If there is no CA-polynomial of degree $n$ and type at most $k$ over $\Fbar$, then there is no CA-polynomial of degree $d$ and type at most $k$ over any field of characteristic $0$.
\end{theorem}

For $k=2$ we make the hypothesis effective (Proposition~\ref{prop:Nn}) and verify it (Proposition~\ref{prop:cert}).

\begin{theorem}\label{thm:main}
Let $3\le n\le 22$ or $n=24$. There is an explicit nonzero integer $N_n$ such that for every prime $p\nmid N_n$ and every $e\ge0$, every CA-polynomial of degree $np^e$ in characteristic $0$ has type at least $3$. For $n\le20$ moreover $2^{31}-1\nmid N_n$. In particular, every CA-polynomial of degree $24$ in characteristic $0$ has type at least $3$.
\end{theorem}

\begin{remark}
For $n\le 19$ the conjecture holds in degree $n$, so $B(n)$ is finite \cite{BLSW} and the conjecture itself holds in degree $np^e$ for every $p\notin B(n)$. The sets $B(n)$ are known for $n\le7$ \cite{BLSW,CS,CLO}, and an upper bound for $B(n)$ is given in \cite{SS}; for $8\le n\le10$, \cite[Table~2]{CLO} gives the smallest prime $p_0(n)\nmid n$ outside $B(n)$, so that every prime $p<p_0(n)$ with $p\nmid n$ lies in $B(n)$, and for $11\le n\le 19$ we are not aware of a published prime outside $B(n)$. Theorem~\ref{thm:main} gives information for all $p\nmid N_n$, without determining $B(n)$; it is new where $p\in B(n)$ or where $B(n)$ is not determined, and in the cases $n=20$ and $n=24$, where the conjecture is open. Table~\ref{tab:fam} lists the cases in which $p\in B(n)$ is established.
\end{remark}

\section{Three lemmas}

\begin{lemma}[affine change]\label{lem:affine}
Let $\lambda\in K^\times$, $\mu\in K$ and $g(x)=\lambda^{-d}f(\lambda x+\mu)$. Then $H_ig(x)=\lambda^{i-d}(H_if)(\lambda x+\mu)$. In particular $g$ is a CA-polynomial if and only if $f$ is, $R\mapsto(R-\mu)/\lambda$ maps recycling sets of $f$ to recycling sets of $g$, and $\typ(g)=\typ(f)$.
\end{lemma}
\begin{proof}
$g(x+t)=\lambda^{-d}f(\lambda x+\mu+\lambda t)=\sum_i\lambda^{i-d}(H_if)(\lambda x+\mu)\,t^i$.
\end{proof}

\begin{lemma}[triangular form]\label{lem:tri}
Let $f=\sum_{j=0}^{d}a_jx^{d-j}$ with $a_0=1$ and $f(0)=0$, and let $\rho:\{1,\dots,d-1\}\to R$ be a map into a set of roots of $f$ with $H_if(\rho(i))=0$. Then $a_d=0$ and, for $1\le m\le d-1$,
\[
a_m=-\sum_{j=0}^{m-1}\binom{d-j}{m-j}a_j\,\theta^{\,m-j},\qquad \theta=\rho(d-m).
\]
In particular every coefficient of $f$ lies in $\Z[R]$. This holds in every characteristic.
\end{lemma}
\begin{proof}
$H_{d-m}f(\theta)=\sum_{j=0}^{m}\binom{d-j}{d-m}a_j\theta^{m-j}$ and the coefficient of $a_m$ is $1$.
\end{proof}

\begin{lemma}[descent]\label{lem:descent}
Let $K$ be a perfect field of characteristic $p$, let $p^e\mid d$, and let $P\in K[x]$ be monic of degree $d$ with $\gcd(P,H_iP)\ne1$ for every $i$ with $p^e\nmid i$. Then:
\begin{enumerate}
\item $P=Q^{p^e}$ for a unique monic $Q\in K[x]$ of degree $d/p^e$;
\item $H_{kp^e}P=(H_kQ)^{p^e}$ for all $k$, and $H_iP=0$ if $p^e\nmid i$;
\item if $P$ is a CA-polynomial, then $Q$ is a CA-polynomial, every recycling set of $P$ is a recycling set of $Q$, and $\typ(Q)\le\typ(P)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) This is the argument of \cite[Prop.~2.6]{BLSW}. Write $P=\sum_ja_jx^{d-j}$ and assume $a_j=0$ for all $j<m$ with $p^e\nmid j$, where $p^e\nmid m$. Then
$H_{d-m}P=\sum_{j\le m}\binom{d-j}{m-j}a_jx^{m-j}$. For $j<m$ with $a_j\ne0$ we have $p^e\mid d-j$ and $p^e\nmid m-j$, so $p\mid\binom{d-j}{m-j}$ by Kummer's theorem (the lowest nonzero base-$p$ digit of $m-j$ sits in a position below $e$, where $d-j$ has digit $0$, so adding $m-j$ and $d-m$ produces a carry). Hence $H_{d-m}P=a_m$ is constant, and $\gcd(P,a_m)\ne1$ forces $a_m=0$. Thus $P$ is a polynomial in $x^{p^e}$, and $P=Q^{p^e}$ since $K$ is perfect.
(2) $P(x+t)=Q(x+t)^{p^e}=\bigl(\sum_kH_kQ(x)t^k\bigr)^{p^e}=\sum_k(H_kQ(x))^{p^e}t^{kp^e}$.
(3) By (2), $P(\theta)=H_{kp^e}P(\theta)=0$ if and only if $Q(\theta)=H_kQ(\theta)=0$. If $Q=(x-\alpha)^{d/p^e}$ then $P=(x-\alpha)^d$.
\end{proof}

\section{Proof of Theorem~\ref{thm:transfer}}

Let $f$ be a CA-polynomial of degree $d$ and type $\le k$ over a field of characteristic $0$, with recycling set $R$, $2\le|R|\le k+1$, and assignment $\rho$ as in Lemma~\ref{lem:tri}.

\emph{Step 1: algebraic coefficients.} Fix two distinct elements $\theta_0,\theta'$ of $R$. The coefficients of $f$, the elements of $R$ and $(\theta_0-\theta')^{-1}$ generate a nonzero finitely generated $\Q$-algebra $A$, and the conditions $f(\theta)=0$ ($\theta\in R$), $H_if(\rho(i))=0$ are polynomial identities in $A$. A maximal ideal of $A$ has residue field a number field; the induced specialization preserves these identities and $\theta_0\ne\theta'$. We may therefore assume that $f$ and $R$ are defined over a number field $L$.

\emph{Step 2: integral model.} Let $\mathfrak p$ be a prime of $L$ above $p$, with valuation $v$ and valuation ring $\mathcal O$. Choose $\theta_1\in R\setminus\{\theta_0\}$ minimizing $v(\theta-\theta_0)$, put $\lambda=\theta_1-\theta_0$ and $g(x)=\lambda^{-d}f(\lambda x+\theta_0)$. By Lemma~\ref{lem:affine}, $g$ is a CA-polynomial with recycling set $R'=(R-\theta_0)/\lambda\subset\mathcal O$, and $0,1\in R'$. By Lemma~\ref{lem:tri}, applied to $g$, $R'$ and the transported assignment, all coefficients of $g$ lie in $\Z[R']\subset\mathcal O$.

\emph{Step 3: reduction.} Let $\bar g\in\Fbar[x]$ be the reduction. For each $i$, $\bar g$ and $H_i\bar g=\overline{H_ig}$ vanish at the reduction of $\rho'(i)$. Since $\bar g(0)=\bar g(1)=0$, $\bar g$ is not a power of a linear polynomial. Thus $\bar g$ is a CA-polynomial of degree $d$ over $\Fbar$ with a recycling set of at most $k+1$ elements.

\emph{Step 4: descent.} By Lemma~\ref{lem:descent} with $p^e\mid d$, $\bar g=Q^{p^e}$ with $Q$ a CA-polynomial of degree $n$ and $\typ(Q)\le\typ(\bar g)\le k$, contrary to the hypothesis. \qed

\section{Type at most two: the integer \texorpdfstring{$N_n$}{N\_n}}

Fix $n\ge3$. For $\sigma:\{1,\dots,n-1\}\to\{0,1,2\}$ with $\sigma(n-1)=0$, let $F_\sigma=\sum_{m=0}^na_mx^{n-m}\in\Z[y][x]$ be defined by $a_0=1$, $a_n=0$ and the recursion of Lemma~\ref{lem:tri} with $\theta=0,1,y$ according as $\sigma(m)=0,1,2$. Put
\[
E_1^\sigma(y)=F_\sigma(1),\qquad E_2^\sigma(y)=F_\sigma(y).
\]
For $\emptyset\ne S\subseteq\{1,\dots,n-2\}$ let $c_n(S)\in\Z$ be the value $F_\sigma(1)$ for $\sigma=\mathbf 1_S$ (no label $2$). By induction $\deg_ya_m\le m$, so $\deg E_2^\sigma\le n$.

\begin{lemma}\label{lem:lc}
The coefficient of $y^n$ in $E_2^\sigma$ is $c_n(\sigma^{-1}(2))$, and $E_1^\sigma(0)=c_n(\sigma^{-1}(1))$. If $\sigma'$ is obtained from $\sigma$ by exchanging the labels $1$ and $2$, then $E_1^\sigma(y)=y^nE_2^{\sigma'}(1/y)$ and $E_2^\sigma(y)=y^nE_1^{\sigma'}(1/y)$.
\end{lemma}
\begin{proof}
Put $b_m(u)=u^ma_m(1/u)\in\Z[u]$. Multiplying the recursion for $a_m$ at $y=1/u$ by $u^m$ gives $b_m=-\sum_{j<m}\binom{n-j}{m-j}b_j\,(u\theta)^{m-j}$ with $u\theta=0,u,1$ for the labels $0,1,2$ of $\sigma$; this is the recursion of $F_{\sigma'}$ at parameter $u$. Hence $E_2^\sigma(y)=\sum_ma_m(y)y^{n-m}=y^n\sum_mb_m(1/y)=y^nE_1^{\sigma'}(1/y)$ and $E_1^\sigma(y)=\sum_m a_m(y)=y^n\sum_m b_m(1/y)y^{m-n}=y^nE_2^{\sigma'}(1/y)$. At $u=0$ the positions labelled $1$ in $\sigma$ are served by $0$ and those labelled $2$ by $1$, so $[y^n]E_2^\sigma=\sum_mb_m(0)=c_n(\sigma^{-1}(2))$. Similarly $E_1^\sigma(0)$ is the value at $x=1$ of the recursion in which label $2$ is served by $0$, that is $c_n(\sigma^{-1}(1))$.
\end{proof}

Since $c_n(S)\ne0$ for all $S$ (\cite[\S2.2]{CLO}, \cite{Mar}), $E_2^\sigma$ has degree exactly $n$. Let $\Sigma_n$ be the set of $\sigma$ using both labels $1$ and $2$, and define
\[
N_n=\prod_{\emptyset\ne S\subseteq\{1,\dots,n-2\}}c_n(S)\cdot\prod_{\sigma\in\Sigma_n}\Res_y\bigl(E_1^\sigma,E_2^\sigma\bigr)\in\Z .
\]

\begin{proposition}\label{prop:Nn}
Let $p$ be a prime. There is a CA-polynomial of degree $n$ and type at most $2$ over $\Fbar$ if and only if $p\mid N_n$.
\end{proposition}
\begin{proof}
Let $P$ be such a polynomial with a minimal recycling set $R$ and assignment $\rho$. Since $P(\theta_0)=P'(\theta_0)=0$ for $\theta_0=\rho(1)$, choose $\theta_1\in R\setminus\{\theta_0\}$ and apply Lemma~\ref{lem:affine} with $\mu=\theta_0$, $\lambda=\theta_1-\theta_0$. Now $R=\{0,1\}$ or $R=\{0,1,z\}$ with $z\notin\{0,1\}$, and $\rho(1)=0$. Let $\sigma(m)\in\{0,1,2\}$ be the label of $\rho(n-m)$ (with $0,1,z$ labelled $0,1,2$); then $\sigma(n-1)=0$ and, by Lemma~\ref{lem:tri}, $P=F_\sigma\bmod p$ evaluated at $y=z$.

If $p$ divides some $c_n(S)$, then $p\mid N_n$; assume not. If $R=\{0,1\}$, then $S=\sigma^{-1}(1)\ne\emptyset$ (otherwise $P=x^n$) and $0=P(1)\equiv c_n(S)$, a contradiction. If $R=\{0,1,z\}$, minimality gives $\sigma\in\Sigma_n$, and $z$ is a common root of $\bar E_1^\sigma,\bar E_2^\sigma$. Since $p\nmid c_n(\sigma^{-1}(2))=\mathrm{lc}(E_2^\sigma)$, we have $\Res(E_1^\sigma,E_2^\sigma)\equiv\pm\,\mathrm{lc}(E_2^\sigma)^{\delta}\Res(\bar E_1^\sigma,\bar E_2^\sigma)\equiv0\pmod p$ for some $\delta\ge0$ (and $\Res(E_1^\sigma,E_2^\sigma)\equiv0$ directly if $\bar E_1^\sigma=0$). Hence $p\mid N_n$.

Conversely, if $p\mid c_n(S)$ for some $S$, then $F_{\mathbf 1_S}\bmod p$ satisfies all the conditions with recycling set $\{0,1\}$ and has the roots $0\ne1$, so it is a CA-polynomial of type $1$. If $p\mid\Res(E_1^\sigma,E_2^\sigma)$ and $p\mid\mathrm{lc}(E_2^\sigma)=c_n(\sigma^{-1}(2))$, the previous case applies. If $p\mid\Res(E_1^\sigma,E_2^\sigma)$ and $p\nmid\mathrm{lc}(E_2^\sigma)$, then $\bar E_1^\sigma,\bar E_2^\sigma$ have a common root $z\in\Fbar$ (or $\bar E_1^\sigma=0$ and $z$ is any root of $\bar E_2^\sigma$), and $F_\sigma(z)\bmod p$ is a CA-polynomial with recycling set $\{0,1,z\}$.
\end{proof}

\begin{proposition}\label{prop:cert}
For $3\le n\le 20$, $N_n\ne0$ and $q=2^{31}-1$ does not divide $N_n$. Moreover $N_{21}$, $N_{22}$ and $N_{24}$ are nonzero.
\end{proposition}
\begin{proof}[Verification]
For $n\le20$ and all $S$, $c_n(S)$ was computed exactly; none is $0$ or divisible by $q$ (for $n=20$ these are $2^{18}-1$ values). For every $n$ one has $c_n(S)\ne0$ \cite[\S2.2]{CLO}, \cite{Mar}, which is all that is used below for $n=21,22,24$. For every $\sigma\in\Sigma_n$ whose first nonzero label is $1$, it was checked that $\gcd(\bar E_1^\sigma,\bar E_2^\sigma)=1$ in $\mathbb F_q[y]$; as $q\nmid\mathrm{lc}(E_2^\sigma)=c_n(\sigma^{-1}(2))$ (by the values above for $n\le20$, and checked for each such $\sigma$ for $n\ge21$), this gives $q\nmid\Res(E_1^\sigma,E_2^\sigma)$. Every $\sigma\in\Sigma_n$ is of this form or is $\tau'$ for such a $\tau$. In the latter case, a common root $\zeta$ of $\bar E_1^{\sigma},\bar E_2^{\sigma}$ would satisfy $\zeta\ne0$, since $\bar E_1^\sigma(0)=c_n(\sigma^{-1}(1))\not\equiv0$, and then $1/\zeta$ would be a common root for $\tau$ by Lemma~\ref{lem:lc}; so again $q\nmid\Res(E_1^\sigma,E_2^\sigma)$. The number of such $\sigma$ is $(3^{n-2}-2^{n-1}+1)/2$; for $n=20,21,22,24$ it is $193\,448\,101$, $580\,606\,446$, $1\,742\,343\,625$ and $15\,686\,335\,501$. For $n=21$ the gcd condition modulo $q$ holds for all of them; for $n=22$ and $n=24$ it holds except for three and five maps $\sigma$ respectively, listed in the ancillary files; for each of these, $\gcd(\bar E_1^\sigma,\bar E_2^\sigma)=1$ modulo $10^9+7$, which does not divide $\mathrm{lc}(E_2^\sigma)$, so again $\Res(E_1^\sigma,E_2^\sigma)\ne0$; for $n=21,22,24$ the reflected maps are handled as above with $\mathbb C$ in place of $\overline{\mathbb F}_q$, using only $c_n(S)\ne0$ for all $S$. The computation was done with two implementations of the same algorithm, in Python and in C; the ancillary file \texttt{verify\_ca\_type.py} repeats it for $n\le12$ together with all checks of Section~5, and \texttt{run\_t2f.py}, which compiles and runs a C program, covers $n\le22$ and $n=24$.
\end{proof}

\begin{remark}\label{rem:mas}
For $n=20$ and $n=24$ the certificate covers all $3^{n-2}$ maps $\sigma$ (half of $\Sigma_n$ directly, the other half by Lemma~\ref{lem:lc}, and the maps without label $2$ through the values $c_n(S)$), including those with $\sigma(1)=0$, i.e.\ those where the root of $H_{n-1}f$ (the barycentre of the roots) is the multiple root. The enumeration of \cite[Thm.~7.10]{Mas} is carried out with $y_{n-1}=1$.
\end{remark}

\section{Proof of Theorem~\ref{thm:main} and explicit families}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:transfer} with $k=2$, Proposition~\ref{prop:Nn} and Proposition~\ref{prop:cert}.

For a given prime $p$, deciding whether $p\mid N_n$ is a computation over $\mathbb F_p$: one checks $p\nmid c_n(S)$ for all $S$ and $\gcd(\bar E_1^\sigma,\bar E_2^\sigma)=1$ for all $\sigma\in\Sigma_n$. By Proposition~\ref{prop:Nn} every prime divisor of $N_n$ lies in $B(n)$; for $n=5,6$ the prime divisors of $N_n$ up to $3\cdot10^4$ are indeed elements of the published lists, and the primes $p_0(7),p_0(8),p_0(9),p_0(10)=127,419,941,3803$ of \cite[Table~2]{CLO}, which lie outside $B(n)$, do not divide $N_n$, as they must. Running the test on the known elements of $B(n)$ gives Table~\ref{tab:fam}; for $n=8,9,10$ these are the primes $n<p<p_0(n)$, and the witnesses of Table~\ref{tab:wit}. The row $n=7$, and the part of the row $n=8$ beyond $p_0(8)$, contain only primes for which Table~\ref{tab:wit} gives a witness; they are not exhaustive.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
$n$ & primes $p\in B(n)$ with $p\nmid N_n$ & source of $p\in B(n)$\\
\midrule
$5$ & $8009$ & \cite{CS,CLO}\\
$6$ & $983, 1087, 1187, 1901, 2287, 3877, 4943, 6983, 15131, 150203, 266587,$ & \cite{CLO}\\
    & $547061, 685177, 885061, 17250187, 9348983563, 70016757407,$ & \\
    & $2610767527031, 225833117528659, 7390044713023799, 51313000813080529$ & \\
$7$ & $53, 101, 131, 163, 191, 229, 317, 331, 359, 419, 433, 509, 569$ & Table~\ref{tab:wit}\\
$8$ & $167, 211, 251, 281, 293, 347, 373, 397$ & \cite[Table~2]{CLO}\\
    & $421, 433, 439, 509, 541, 571, 587, 593, 599$ & Table~\ref{tab:wit}\\
$9$ & $439, 463, 521, 557, 593, 613, 661, 677, 709, 739, 757,$ & \cite[Table~2]{CLO}\\
    & $769, 787, 811, 887, 919$ & \\
$10$ & $103$ primes $919\le p\le 3761$, listed in the ancillary files & \cite[Table~2]{CLO}\\
$20$ & all $p\nmid 20N_{20}$, e.g.\ $p=2^{31}-1$ & ($20$ is open)\\
$24$ & all $p\nmid 24N_{24}$ & ($24$ is open)\\
\bottomrule
\end{tabular}
\medskip
\caption{Degrees $np^e$ ($e\ge1$) in which every characteristic-$0$ CA-polynomial has type $\ge3$.}\label{tab:fam}
\end{table}

Each polynomial $f\in\mathbb F_p[x]$ of Table~\ref{tab:wit} (degree $n=7$ or $8$) shares a root with $H_if$ for $1\le i\le n-1$ and has at least four distinct roots in $\mathbb F_p$, so it is a CA-polynomial and $p\in B(n)$. By Proposition~\ref{prop:Nn} and Table~\ref{tab:fam}, none of these primes admits a CA-polynomial of degree $n$ and type at most $2$; the witnesses have recycling sets $\{0,1,y,w\}$ with $y,w\in\mathbb F_p$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrl@{}}
\toprule
$n$ & $p$ & CA-polynomial of degree $n$ over $\mathbb F_p$\\
\midrule
$7$ & $53$ & $x^{7}+46x^{6}+51x^{4}+15x^{3}+46x^{2}$\\
$7$ & $101$ & $x^{7}+94x^{6}+12x^{5}+5x^{4}+23x^{3}+67x^{2}$\\
$7$ & $131$ & $x^{7}+110x^{5}+43x^{4}+111x^{3}+128x^{2}$\\
$7$ & $163$ & $x^{7}+156x^{6}+41x^{5}+28x^{4}+72x^{3}+28x^{2}$\\
$7$ & $191$ & $x^{7}+184x^{6}+24x^{5}+164x^{4}+189x^{3}+11x^{2}$\\
$7$ & $229$ & $x^{7}+222x^{6}+153x^{4}+82x^{3}$\\
$7$ & $317$ & $x^{7}+310x^{6}+143x^{5}+140x^{4}+40x^{2}$\\
$7$ & $331$ & $x^{7}+324x^{6}+168x^{5}+169x^{2}$\\
$7$ & $359$ & $x^{7}+352x^{6}+75x^{5}+331x^{4}+318x^{3}$\\
$7$ & $419$ & $x^{7}+398x^{5}+137x^{4}+272x^{3}+30x^{2}$\\
$7$ & $433$ & $x^{7}+426x^{6}+226x^{5}+213x^{4}$\\
$7$ & $509$ & $x^{7}+502x^{6}+191x^{4}+145x^{3}+179x^{2}$\\
$7$ & $569$ & $x^{7}+562x^{6}+568x^{5}+135x^{4}+441x^{2}$\\
$8$ & $167$ & $x^{8}+159x^{7}+48x^{6}+121x^{5}+58x^{3}+114x^{2}$\\
$8$ & $211$ & $x^{8}+203x^{7}+112x^{5}+155x^{4}+79x^{3}+83x^{2}$\\
$8$ & $251$ & $x^{8}+243x^{7}+186x^{6}+181x^{4}+47x^{3}+95x^{2}$\\
$8$ & $281$ & $x^{8}+273x^{7}+85x^{5}+38x^{4}+151x^{3}+14x^{2}$\\
$8$ & $293$ & $x^{8}+285x^{7}+183x^{6}+201x^{5}+124x^{4}+211x^{3}+167x^{2}$\\
$8$ & $347$ & $x^{8}+339x^{7}+241x^{6}+74x^{5}+42x^{4}+344x^{3}$\\
$8$ & $373$ & $x^{8}+365x^{7}+46x^{5}+300x^{4}+34x^{2}$\\
$8$ & $421$ & $x^{8}+413x^{7}+28x^{6}+314x^{5}+403x^{4}+212x^{3}+313x^{2}$\\
$8$ & $433$ & $x^{8}+425x^{7}+43x^{6}+122x^{5}+44x^{3}+231x^{2}$\\
$8$ & $439$ & $x^{8}+431x^{7}+254x^{5}+257x^{4}+168x^{3}+206x^{2}$\\
$8$ & $509$ & $x^{8}+501x^{7}+237x^{6}+65x^{3}+214x^{2}$\\
$8$ & $541$ & $x^{8}+485x^{5}+174x^{4}+422x^{2}$\\
$8$ & $571$ & $x^{8}+563x^{7}+546x^{5}+373x^{4}+124x^{3}+106x^{2}$\\
$8$ & $587$ & $x^{8}+579x^{7}+167x^{6}+355x^{5}+74x^{4}+499x^{3}+86x^{2}$\\
$8$ & $593$ & $x^{8}+585x^{7}+402x^{6}+198x^{4}$\\
$8$ & $599$ & $x^{8}+591x^{7}+429x^{6}+440x^{5}+168x^{3}+168x^{2}$\\
\bottomrule
\end{tabular}
\medskip
\caption{Witnesses for $p\in B(7)$ and $p\in B(8)$.}\label{tab:wit}
\end{table}

For the degrees in Table~\ref{tab:fam} the conjecture is not covered by the method of \cite{BLSW,DdJ}, which needs a prime $r$ with $d=n'r^{e'}$, $r\nmid n'$, and no CA-polynomial of degree $n'$ over $\overline{\mathbb F}_r$. If $r\nmid n'$ and $n'>r$, there is such a CA-polynomial: write $n'=\sum_j n'_jr^j$ in base $r$, let $m=n'_hr^h$ be its leading term, so that $1\le n'-m$ because $n'_0\ne0$, and put $f=x^{n'-m}(x^m-1)=x^{n'}-x^{n'-m}$. Then $H_if=\binom{n'}{i}x^{n'-i}-\binom{n'-m}{i}x^{n'-m-i}$ vanishes at $0$ for $i\ne n'-m$, while $H_{n'-m}f=\binom{n'}{m}x^m-1\equiv x^m-1$ by Lucas' theorem vanishes at the root $1$ of $f$. In every row $p>n$: for $n\in\{20,24\}$ this holds because a prime $p<n$ with $p\nmid n$ divides $N_{n}$ by the construction just given and Proposition~\ref{prop:Nn}. If $r\nmid d$ (that is, $e'=0$ and $n'=d$), the same construction applies when $r<d$, while a prime $r>d$ would require deciding the absence of CA-polynomials of degree $d$ itself over $\overline{\mathbb F}_r$, which we are not aware of for these degrees. For $d=np^e$ ($e\ge1$) as in the table, every prime $r\ne p$ dividing $d$ divides $n<p$, so its cofactor $n'$ satisfies $r\nmid n'$ and $n'\ge p^e>r$; and for $r=p$ the cofactor is $n$ with $p\in B(n)$, or $n\in\{20,24\}$, where the absence of CA-polynomials of degree $n$ in characteristic $p$ is not known.

\section{Type at least four}

Theorem~\ref{thm:transfer} holds for every $k$. For $k=3$ its hypothesis in degree $n$ and characteristic $p$, with $p\nmid N_n$, reduces to the absence of CA-polynomials of type exactly $3$. As in Proposition~\ref{prop:Nn}, such a polynomial can be normalized to have the recycling set $\{0,1,y,w\}$, with $0$ serving $H_1$ and with the labels $1,2,3$ of the roots $1,y,w$ in order of first appearance along $m=1,\dots,n-2$. Lemma~\ref{lem:tri} gives $F_\sigma\in\Z[y,w][x]$ for each such labelling $\sigma$, and the polynomial exists if and only if, for some $\sigma$, the three polynomials
\[
A_\sigma=F_\sigma(1),\qquad B_\sigma=F_\sigma(y),\qquad C_\sigma=F_\sigma(w)
\]
have a common zero in $\Fbar^2$; any such zero gives a CA-polynomial of type at most $3$, since its roots $0,1$ are distinct. The number of maps $\sigma$ is $10$, $350$, $1701$ and $7770$ for $n=6,8,9,10$.

\begin{proposition}\label{prop:t3}
For the pairs $(n,p)$ with $n=6$, $p\in\{983,1901,51313000813080529\}$; $n=8$, $p=397$; $n=9$, $p\in\{613,757\}$; $n=10$, $p\in\{1667,\allowbreak 1933,\allowbreak 2053,\allowbreak 2549,\allowbreak 2621,\allowbreak 2683,\allowbreak 2957,\allowbreak 3167,\allowbreak 3221,\allowbreak 3229,\allowbreak 3313,\allowbreak 3449,\allowbreak 3697\}$, there is no CA-polynomial of degree $n$ and type at most $3$ over $\Fbar$.
\end{proposition}

\begin{proof}[Verification]
Type at most $2$ is excluded by $p\nmid N_n$ (Section~5). For every $\sigma$,
\begin{gather*}
\gcd\bigl(\Res_w(A_\sigma,C_\sigma),\Res_w(B_\sigma,C_\sigma)\bigr)=1\ \text{in }\mathbb F_p[y]\quad\text{or}\\ \gcd\bigl(\Res_y(A_\sigma,B_\sigma),\Res_y(C_\sigma,B_\sigma)\bigr)=1\ \text{in }\mathbb F_p[w];
\end{gather*} since a common zero $(y_0,w_0)$ makes $y_0$ a common root of the first two resultants and $w_0$ of the last two, no $\sigma$ admits a common zero. Independently, for $n\le9$ and for $n=10$ with $p\in\{1667,3697\}$, a Gr\"obner basis of $(A_\sigma,B_\sigma,C_\sigma)$ over $\mathbb F_p$ was computed for every $\sigma$ and found to be $\{1\}$. For the other primes of the row $n=10$ only the resultant certificate was computed; the same program, run on the $90$ other primes of that row, found the common zeros confirmed by Gr\"obner bases. For $n=6$ and $n=8$ the resultant certificate is repeated by the ancillary file \texttt{verify\_type4.py}, and for $n=9,10$ by \texttt{type3\_check.py}, which requires \texttt{sympy}.
\end{proof}

\begin{corollary}\label{cor:t4}
For the pairs $(n,p)$ of Proposition~\ref{prop:t3} and every $e\ge0$, every CA-polynomial of degree $np^e$ in characteristic $0$ has type at least $4$, that is, at least five recycled roots.
\end{corollary}

All these primes lie in $B(n)$ (\cite[Table~1]{CLO} for $n=6$, \cite[Table~2]{CLO} for $n=8,9,10$), so CA-polynomials of type at least $4$ exist in these characteristics. For $n=6$ this is confirmed directly: a CA-polynomial of degree $6$ and type $4$ has a double root and four simple roots, each serving exactly one of $H_2,\dots,H_5$, and Table~\ref{tab:t4} gives one for each of the three primes, with five distinct recycled roots in $\mathbb F_p$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rl@{}}
\toprule
$p$ & CA-polynomial of degree $6$ and type $4$ over $\mathbb F_p$ (recycled roots)\\
\midrule
$983$ & $x^6+977x^5+804x^4+241x^3+926x^2$ \quad $(0,1,13,549,426)$\\
$1901$ & $x^6+1895x^5+1782x^4+1698x^3+327x^2$ \quad $(0,1,564,428,914)$\\
$51313000813080529$ & $x^6+51313000813080523x^5+48712599420079589x^4$\\
 & $\quad+35570669974212077x^3+18342732231869397x^2$\\
 & \quad $(0,\,1,\,14982068566704741,\,28063784095573572,\,8267148150802221)$\\
\bottomrule
\end{tabular}
\medskip
\caption{CA-polynomials of type $4$ in degree $6$.}\label{tab:t4}
\end{table}

For the $18$ other primes of the row $n=6$ of Table~\ref{tab:fam} (by Gr\"obner bases) and for the other primes of the rows $n=7,8$ (Table~\ref{tab:wit}), CA-polynomials of type $3$ exist over $\Fbar$. For the other $14$ primes of the row $n=9$ the resultant certificate fails; we have not decided whether CA-polynomials of type $3$ exist there. For the other $90$ primes of the row $n=10$ a common zero exists for some $\sigma$, so CA-polynomials of type $3$ exist.

\end{document}